\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\title{Single-point Wigner-sign testing under photon loss and absolute-efficiency uncertainty}
\author{Lin Tao\\\small Independent Researcher, Shanghai, China\\\small teller.lin@outlook.com\\\small ORCID: 0009-0004-1291-515X}
\hypersetup{pdfauthor={Lin Tao}}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We test the sign of the Wigner function at one prescribed point
from photon counts after a known displacement and pure loss.
The true mean photon number is at most one after displacement
and before loss. For fixed calibrated efficiency the logarithm
of the minimax trial count is of order \(1/\kappa\), where
\(\kappa\) is the promised parity magnitude. A physical
opposite-parity pair proves the lower bound even with adaptive
attenuation; bounded analytic normalization at the parity
boundary and finite fitting give the upper bound. When one
absolute efficiency is fixed but unknown in a closed interval,
we obtain an exact overlap threshold for the two count-law
classes. A fixed fractional margin below its small-\(\kappa\)
scale preserves the sample exponent. Neither global Wigner
positivity nor a finite-dynamic-range hardware guarantee is
inferred.
\end{abstract}
\section{Exact statistical model}

Let \(p=(p_j)_{j\ge0}\) be the photon-number law of the displaced state before loss, and set
\[
 \mu(p)=\sum_{j\ge0}j p_j\le1,\qquad
 \Pi(p)=\sum_{j\ge0}(-1)^j p_j .
\]
The hypotheses are the two full classes \({\cal P}_+=\{p:\mu(p)\le1,\ \Pi(p)\ge\kappa\}\) and \({\cal P}_-=\{p:\mu(p)\le1,\ \Pi(p)\le-\kappa\}\). Parity is the Wigner value at the prescribed point up to its positive normalization, \(2/\pi\) in the convention of Laiho et al. An arbitrary number law in these classes is realized by a diagonal density operator after displacement, and by applying the inverse of the known displacement one obtains an admissible original state. Conversely, coherences in the displaced density matrix affect neither the parity nor the photon count after pure loss. Indeed the count POVM pulled back through a pure-loss beam splitter with vacuum environment is diagonal: on a number input \(j\) the probability of output \(m\) is \(\binom jm\eta^m(1-\eta)^{j-m}\), and for fixed \(m\) different input numbers have orthogonal environment numbers. Thus there is no relaxation of the quantum experiment in reducing it to the thinning map
\[
 (T_\eta p)_m=\sum_{j\ge m}p_j\binom jm\eta^m(1-\eta)^{j-m}.
\]
Fresh trials are i.i.d. before optional adaptive attenuation. The extra attenuation can lower the total survival probability on a trial as a function of previously allowed data and randomization, but does not add a measured environment or another observable.

Define \(P(z)=\sum_{j\ge0}p_jz^j\). The count generating function is
\[
 \sum_{m\ge0}(T_\eta p)_m z^m=P(1-\eta+\eta z),\qquad |z|\le1 .
 \tag{1}
\]
The absolute convergence on the closed disk follows from normalization, and the absolute convergence of the first derivative from the mean constraint. Norms of signed laws below are the \(\ell^1\) norm; total variation between laws is half this norm. Logarithms are natural.

\begin{theorem}\label{thm:known}
At each fixed \(0<\eta<1\), the least trial budget \(n_{\min}\)
for error at most \(1/4\) uniformly under either parity promise
satisfies \(\log n_{\min}=\Theta_\eta(1/\kappa)\) as
\(\kappa\downarrow0\). The lower bound includes causal attenuation
and adaptive decisions under the stated observation restriction.
\end{theorem}

\section{An opposite-parity pair and its transmitted distance}

For \(0<\kappa\le1/2\) set \(N=\lfloor1/\kappa\rfloor\ge2\). Set \(r=(\delta_0+\delta_1)/2\), whose parity is zero and mean is \(1/2\). Let \(b_N^+\) and \(b_N^-\) be the \(\mathrm{Bin}(N,1/2)\) law conditioned on even and odd parity, respectively. Both conditioning events have probability \(1/2\). Their generating polynomials are
\[
 B_N^\pm(z)=\left(\frac{1+z}{2}\right)^N
             \ \pm\left(\frac{1-z}{2}\right)^N .
\]
In particular the coefficients are nonnegative with disjoint even/odd supports. Both means are \(N/2\), because the derivative of the second term at \(z=1\) vanishes for \(N\ge2\). Take
\[
 p_\pm=(1-\kappa)r+\kappa b_N^\pm .
\]
They have parity exactly \(\pm\kappa\) and mean \((1-\kappa+\kappa N)/2\le1\). These are legitimate density operators, not signed perturbations used as states.

The difference of their pre-loss polynomials is \(2\kappa((1-z)/2)^N\). After (1) it is \(2\kappa\eta^N((1-z)/2)^N\), so summing the absolute coefficients gives the exact one-trial total variation
\[
 \mathrm{TV}(T_\eta p_+,T_\eta p_-)=\kappa\eta^N .                       \tag{2}
\]
Further attenuation chosen at any step is a stochastic simulation from a fresh count at maximum efficiency. Given a simulated history, apply its chosen transmission fraction \(\lambda\in[0,1]\) to that step's \(\eta\)-count by binomial thinning with survival \(\lambda\), which gives exactly the law \(T_{\lambda\eta}p\) for either state. Run the complete adaptive policy on those simulated observations, using independent auxiliary randomness; the actual settings, counts and decision are a common Markov kernel of the \(n\) maximum-efficiency counts. This applies also to stopping with a deterministic budget \(n\), by ignoring unused samples. Total variation contracts under that kernel. By maximal coupling and the union bound, the \(n\)-sample product total variation at maximum efficiency is at most \(n\kappa\eta^N\). A test with each error at most \(1/4\) needs total variation at least \(1/2\) for this pair. Consequently
\[
 n_{\min}\ge(2\kappa\eta^N)^{-1},\qquad
 \log n_{\min}\ge \lfloor1/\kappa\rfloor\log(1/\eta)+\log(1/(2\kappa)).
 \tag{3}
\]
A tighter product comparison is unnecessary at the requested logarithmic order.

\section{Uniform separation at the boundary without a loglog loss}

Consider any two admissible pre-loss laws, and write \(F(z)=P(z)-P'(z)\), \(A=|F(-1)|>0\), and \(t=\|T_\eta p-T_\eta p'\|_1\). Then \(A\le2\) and
\[
 |F(z)|\le A+2|1+z|\qquad (|z|\le1),\qquad
 |F(z)|\le t \quad (|z-(1-\eta)|\le\eta).                               \tag{4}
\]
The first inequality integrates the derivative along the segment from \(-1\) to \(z\); \(\sum j|p_j-p'_j|\le2\) gives the uniform derivative bound. The second follows from (1) by bounding the count coefficients in absolute value. If \(t=0\), the identity theorem gives \(F=0\), incompatible with \(A>0\).

Use the analytic normalization
\[
 H(z)=\frac{F(z)}{A+1+z}.
\]
The pole lies outside the closed unit disk, and \(\operatorname{Re}(1+z)\ge0\) there. Therefore \(|A+1+z|\ge\max\{A,|1+z|\}\), and (4) implies \(\sup_{\mathbb D}|H|\le3\). At the interior point \(z_*=-1+A/4\), the derivative bound also gives \(|F(z_*)|\ge A/2\). Since \(A+1+z_*=5A/4\),
\[
 |H(z_*)|\ge2/5.                                                        \tag{5}
\]
This division is a proof device using the difference between any two candidate laws. The actual decision rule below does not need \(A\) as input. It is an elementary harmonic majorant in multiplicative form: the analytic denominator absorbs the first-order variation near \(-1\) without replacing the boundary value by a global bound of order one for \(F\) itself.

For an explicit harmonic measure, map the disk to the right half-plane by \(w=(1+z)/(1-z)\). The observation disk in (4) becomes \(\operatorname{Re}w\ge(1-\eta)/\eta\). In fact inserting \(z=(w-1)/(w+1)\) into \(|z-(1-\eta)|^2\le\eta^2\) gives exactly that inequality after multiplying by \(|w+1|^2\). On the vertical line \(\operatorname{Re}w=1/\eta\), the observation bound applies, and also
\[
 |1+z|=\frac{2|w|}{|w+1|}\ge1
\]
since \(|w|\ge1\). Thus \(|H|\le t\) on this line. On the line \(\operatorname{Re}w=0\) the bound is \(3\); these bounds also hold by continuous extension to finite boundary points. The composed function is analytic and bounded in the strip. Hadamard's three-lines inequality at \(w_*=(1+z_*)/(1-z_*)=A/(8-A)\) gives
\[
 \frac25\le 3^{1-\lambda}t^\lambda,\qquad
 \lambda=\frac{\operatorname{Re}w_*}{1/\eta}=\frac{\eta A}{8-A}\ge\frac{\eta A}{8}.
\]
It follows that
\[
 t\ge3\exp\!\left(-\frac{8\log(15/2)}{\eta A}\right).                    \tag{6}\label{eq:boundary444}
\]
The interpolation exponent is proportional to the distance of \(z_*\) from \(-1\), but the normalized value at \(z_*\) is bounded below by a constant, not by \(A\). Applying the same interpolation directly to \(F\) with only a constant global supremum would give a \(\log(1/A)\) penalty in the exponent. The normalized estimate avoids it using only a first moment, with no control of higher photon-number tails. For all \(p_+\in{\cal P}_+\), \(p_-\in{\cal P}_-\), \(A\ge2\kappa\); a convenient simultaneous separation is
\[
 \|T_\eta p_+-T_\eta p_-\|_1\ge s_\kappa,\qquad
 s_\kappa=\exp\!\left[-\frac{4\log(15/2)}{\eta\kappa}\right].              \tag{7}
\]
The constants are not claimed sharp as functions of \(\eta\).

\section{A finite minimum-distance test under the composite promises}

The following count processing and optimization use known \(\eta,\kappa\) only. Use the ideal detector at \(\eta\) with no extra attenuation. Put \(K=\lceil32/s_\kappa\rceil\), \(M=\lceil64/s_\kappa\rceil\). Bin the output as \(0,1,\ldots,K,>K\) (dimension \(d=K+2\)) after counting and call the binning map \(C_K\). This last bin is an actual overflow event of the ideal count data, not a replacement of the physical detector by an uncalibrated finite-response instrument.

For any true output law \(q=T_\eta p\), its mean is \(\eta\mu(p)\le\eta\), so \(q(>K)\le\eta/(K+1)\le s_\kappa/32\). For any pair across the promises, compressing the signed difference loses at most the sum of the two tails in its \(\ell^1\) norm, leaving separation at least \(15s_\kappa/16\) by (7).

For the finite-dimensional fit, constrain latent number laws to support \(\{0,\ldots,M\}\), with the same normalization, mean and parity inequalities, and denote the two resulting compressed count-law sets by \({\cal Q}^{K,M}_\pm\). Their cross-separation is still at least \(15s_\kappa/16\), since they are images of subsets of the original promises. No promised law is far from the modeled set on its own side: move the latent probability above \(M\) to \(0\) if even and \(1\) if odd. This preserves parity exactly (including the two promise boundaries), cannot increase the mean, and changes \(p\) in \(\ell^1\) by at most \(2p(>M)\le2/(M+1)\le s_\kappa/32\). Thinning and binning contract that norm, so every true compressed law \(Q\) is within \(s_\kappa/32\) of its modeled set. This is a fitting approximation, not a physical state truncation.

On the empirical compressed law \(\widehat Q\), compute its two \(\ell^1\) distances to \({\cal Q}^{K,M}_\pm\) and choose the smaller. These are finite linear programs: use the \(M+1\) latent probabilities as variables; constrain nonnegativity, normalization, mean and signed parity; multiply by the known binned binomial matrix and use nonnegative slack variables for absolute deviations. Both signs are feasible for the small \(\kappa\) of interest. With independently measured trials,
\[
 \mathbb E\|\widehat Q-Q\|_1
   \le \sum_{i=1}^d\sqrt{Q_i(1-Q_i)/n}\le\sqrt{d/n}.
\]
For \(n\ge1024 d/s_\kappa^2\), Markov gives \(\|\widehat Q-Q\|_1\le s_\kappa/8\) with probability at least \(3/4\), uniformly in either composite class. On this event the distance to the true modeled side is at most \(5s_\kappa/32\); the distance to the opposite side is at least \(15s_\kappa/16-5s_\kappa/32\). There is ample strict slack even if both optimization errors are at most \(s_\kappa/16\). Thus
\[
 n_{\min}\le C s_\kappa^{-3},\qquad
 \log n_{\min}\le\frac{12\log(15/2)}{\eta\kappa}+O(1).                   \tag{8}
\]
This is a sufficient sample count and finite computation, not an optimal prefactor or a claim of small computational cost. Combining (3) and (8) proves the fixed-\(\eta\) gate.

\section{One unknown absolute efficiency}\label{sec:cal444}
Suppose the known closed efficiency interval is
\([\eta_-,\eta_+]\) with \(0<\eta_-\le\eta_+\le1\).
The hidden value is fixed through all fresh trials, but
competing explanations may choose different values in this interval.
No detector calibration output is available.

\begin{theorem}\label{thm:unknown}
Keep the fixed displacement, mean photon number at most one after displacement and before loss, and the parity promises \(\Pi\ge\kappa\) and \(\Pi\le-\kappa\). The efficiency is fixed across trials but is an unknown nuisance that can take different values under the two hypotheses. Let \(w=1-\eta_-/\eta_+\). For \(0<\kappa\le1\), the two complete count-law classes intersect \emph{if and only if} \(w\ge w_c(\kappa)\), where
\[
 \boxed{
 w_c(\kappa)=
 \begin{cases}
 \text{the unique }u\in(0,1/2]\text{ satisfying }
 2u-3(1-\kappa)u^2+2(1-\kappa)u^3=2\kappa, &0<\kappa\le1/3,\\[2pt]
 \dfrac{2\kappa}{1+\kappa}, &1/3\le\kappa\le1.
 \end{cases}}
 \tag{U1}
\]
The formulas coincide at \(\kappa=1/3\). At \(\kappa=1\) the threshold is the unattainable \(w=1\) for the permitted efficiencies. In particular, \(w_c(\kappa)=\kappa+\tfrac32\kappa^2+O(\kappa^3)\). At the threshold itself there is exact overlap at the two endpoints of the closed efficiency interval. Strictly below threshold there is a uniform finite-sample test for each fixed \((\kappa,\eta_-,\eta_+)\). On the requested margin \(w\le(1-\varepsilon)\kappa\) with fixed \(0<\varepsilon<1\), the tests retain \(\log n_{\min}=\Theta_{\varepsilon,\mathrm{compact}}(1/\kappa)\) as \(\kappa\downarrow0\), uniformly over intervals in a fixed compact subset of \((0,1)\). No matching claim is made in a narrower critical layer.
\end{theorem}

\subsection{Fixed apparatus and exact equality of count laws}

Write \(p\) for the number law of the state after the known displacement and before the unknown pure loss. Let \(P(z)=\sum_{j\ge0}p_j z^j\), \(\mu(p)=\sum j p_j\) and \(\Pi(p)=P(-1)\). The fully resolved count law is \(T_\eta p\), binomial thinning, with generating function \(P(1-\eta+\eta z)\). As in the calibrated experiment, coherences affect neither number counting after pure loss nor the target parity; every admissible number law is realized by a diagonal state in the displaced frame and hence by a physical input state through the inverse of the same fixed displacement. No absolute efficiency information is supplied by an extra observable.

For two candidate efficiencies \(\eta_{\rm h}\ge\eta_{\rm l}>0\), let \(r=\eta_{\rm l}/\eta_{\rm h}\) and \(u=1-r\). Use subscripts \({\rm h},{\rm l}\) for the associated \emph{efficiency} labels, not the parity signs. The thinning semigroup law gives
\[
 T_{\eta_{\rm h}}p_{\rm h}=T_{\eta_{\rm l}}p_{\rm l}
 \quad\Longleftrightarrow\quad p_{\rm h}=T_r p_{\rm l}.                 \tag{U2}
\]
Indeed, the right-hand side gives exact equality by composition. Conversely, equality says that the generating functions of \(p_{\rm h}\) and \(T_r p_{\rm l}\) coincide on the open disk \(\{1-\eta_{\rm h}+\eta_{\rm h}z:|z|<1\}\). This disk is inside the domain of analyticity \(|z|<1\); the identity theorem fixes all coefficients. The mean of the high-efficiency input on the right is \(r\mu(p_{\rm l})\le1\), not an independent obstruction. Its parity is the pre-thinning expectation
\[
 \Pi(T_rp_{\rm l})=\sum_{n\ge0}p_{{\rm l},n}(1-2r)^n.
 \tag{U3}
\]
The accessible fractional separations obey \(0\le u\le w\); the endpoints give \(u=w\). A collision is therefore an exact parity crossing by a single thinning of a legal low-efficiency input. The two possible directions must be checked separately.

\subsection{Negative input at lower efficiency, positive input at higher efficiency}

Let the low-efficiency input satisfy \(\Pi(p_{\rm l})\le-\kappa\), so its odd mass \(a\) obeys \(a\ge a_0=(1+\kappa)/2\). First take \(0<r<1\) with \(r\ge1/2\), and write \(x=2r-1=1-2u\). For \(0<x<1\) the even contributions to (U3) are positive and maximized by putting all even mass at zero. This has no cost in mean and does not change the original parity. The odd contribution is negative, so we must minimize \(\sum_{n\ {\rm odd}}p_{{\rm l},n}x^n\) subject to odd mass \(a\) and available first moment at most one.

The secant through the values at odd integers \(1,3\) is a \emph{lower} support line on the entire odd lattice: \(x^n\ge x+\frac{n-1}{2}(x^3-x)\) for odd \(n\ge1\), by convexity and extension to \(n\ge3\). Its negative slope gives
\[
 \sum_{n\ {\rm odd}}p_{{\rm l},n}x^n
   \ge a x+\frac{1-a}{2}(x^3-x).
\]
Equality is realized with masses \((3a-1)/2\) at \(1\) and \((1-a)/2\) at \(3\), which are nonnegative for the allowed \(a\) and use mean exactly one. The resulting largest output at this \(a\) is
\[
 1-a-a x+\frac{1-a}{2}(x-x^3).
\]
It strictly decreases with \(a\), so the extremum uses \(a=a_0\), with the remaining \(1-a_0\) at zero. The same maximized value holds at \(x=0,1\) by continuity (or direct evaluation of (U3)). Thus for \(0\le u\le1/2\) the exact maximum is
\[
 M_\kappa(u)=
  -\kappa+2u-3(1-\kappa)u^2+2(1-\kappa)u^3.                              \tag{U4}
\]
This is a genuine attained bound, not just an example that crosses the parity gap.

When \(u\ge1/2\), \(y=1-2r=2u-1\in[0,1)\). Now all contributions to (U3) are nonnegative. At a specified odd mass \(a\), the maximum uses all even mass at \(0\) and all odd mass at \(1\), since \(y^n\) decreases in \(n\). Its mean is \(a\le1\). Taking \(a=a_0\) maximizes the resulting \(1-a+ay\), so that
\[
 M_\kappa(u)=-\kappa+(1+\kappa)u,\qquad 1/2\le u<1.                     \tag{U5}
\]
The two maxima agree at \(u=1/2\), with \(M_\kappa(1/2)=(1-\kappa)/2\). Formula (U4) is strictly increasing on its interval: the derivative is \(2-6(1-\kappa)u(1-u)\ge(1+3\kappa)/2\); (U5) is strictly increasing as well. Since \(M_\kappa(0)=-\kappa\), the crossing \(M_\kappa(u)\ge\kappa\) gives exactly (U1), with the \(1/3\) split determined by the value at \(u=1/2\). The root expansion follows by substitution, or by the implicit function theorem at \((u,\kappa)=(0,0)\).

\subsection{Positive input at lower efficiency cannot yield negative parity}

Now \(\Pi(p_{\rm l})\ge\kappa\) and its odd mass \(a\le a_1=(1-\kappa)/2\). For \(u\le1/2\) use \(x=1-2u\in[0,1]\). For \(0<x<1\), \(\sum_{\rm odd}p_n x^n\le a x\), with equality if all odd mass is at \(1\). The even mean is at most \(1-a\) since odd indices are at least one. On the even lattice the secant through \(0,2\) gives \(x^n\ge1+\frac n2(x^2-1)\). Its negative slope and the mean bound give
\[
 \sum_{\rm even}p_n x^n-\sum_{\rm odd}p_n x^n
 \ge (1-a)\frac{1+x^2}{2}-a x .
\]
This is attained by placing the odd mass \(a\) at \(1\) and placing \((1-a)/2\) at each of \(0,2\), with mean exactly one. The lower value decreases with \(a\), hence is minimized at \(a=a_1\), giving
\[
 \inf_{\mu(p)\le1,\,\Pi(p)\ge\kappa}\Pi(T_r p)
   =u^2+\kappa(1-u)^2>0\qquad (0\le u\le1/2).                           \tag{U6}
\]
The endpoints again follow directly. For \(r\le1/2\) the generating argument in (U3) is nonnegative, so the thinned parity is at least zero for every number law. This direction never meets the negative promise, even well above threshold.

Together (U2), (U4)--(U6) prove both necessity and sufficiency of (U1). For sufficiency set the low efficiency to \(\eta_-\), take the indicated maximizing negative input at \(u=w\), and set the high efficiency to \(\eta_+\) with input \(T_{\eta_-/\eta_+}p_{\rm l}\). Their means and parities satisfy the promises and the complete count laws agree exactly. There is no finite or infinite count record that distinguishes this pair. Even if the additional attenuation of the preceding sections is permitted, its entire adaptive transcript can be simulated from the unattenuated output law by thinning each fresh count by the chosen extra fraction; the two simulations have the same law. This uses no auxiliary calibration signal or observation of the discarded beam.

\subsection{Strict subcritical separation and the preserved sample exponent}

Two candidates need not have equal output laws for the ordered-efficiency comparison to help. For arbitrary opposite hypotheses, order them by \(\eta_{\rm h}\ge\eta_{\rm l}\) and compare the laws \(p_{\rm h}\) and \(T_r p_{\rm l}\) \emph{at the same efficiency \(\eta_{\rm h}\)}. Their observed laws are exactly \(T_{\eta_{\rm h}}p_{\rm h}\) and \(T_{\eta_{\rm l}}p_{\rm l}\), and the two comparison inputs both obey the mean cap. Below threshold their parity gap is at least
\[
 a_*=\min\{\kappa,\,\kappa-M_\kappa(w)\}>0 .                               \tag{U7}
\]
In the negative-low case this follows from the monotone maximum; in the positive-low case (U6) or nonnegativity gives a gap of at least \(\kappa\). At a fixed fractional margin \(w\le(1-\varepsilon)\kappa\), a simpler uniform bound is also available: \(p\mapsto T_rp\) changes parity by at most \(2(1-r)\mu(p)\le2u\). Couple each photon to its survival; parity changes only if at least one photon is lost, which has probability at most \(u\mu(p)\). Thus the comparison-input parity gap in either direction is at least \(2\kappa-2u\ge2\varepsilon\kappa\). This estimate is used only for the statistical margin, not to identify the exact overlap threshold.

Equation~\eqref{eq:boundary444} is valid for arbitrary
mean-bounded comparison laws with nonzero parity difference,
not only for a symmetric sign promise. Its constants are
uniform for \(\eta\in[\eta_0,\eta_1]\Subset(0,1)\).
Apply this to the ordered-efficiency comparison. It proves a uniform \(\ell^1\) separation \(s=\exp[-C_{\eta_0}/a_*]\) for every fixed strict subcritical interval. On the fractional margin one can instead take \(a_*=2\varepsilon\kappa\) in this statistical estimate. No statistical approximation is used to infer exact overlap.

\paragraph{Finite test with the unknown efficiency.} Use the complete ideal counts as given. Compress them after counting to \(0,\dots,K,>K\) with \(K=\lceil32/s\rceil\); the output mean is at most one, so both tails are at most \(s/32\). All across-sign binned law distances remain at least \(15s/16\). For fitting, restrict the latent law to \(0,\dots,M\) with \(M=\lceil64/s\rceil\), and constrain it to the original mean and parity promises. Moving its tail to \(0\) or \(1\) according to parity preserves the exact parity and does not increase the mean. The latent law changes by at most \(2/(M+1)\le s/32\) in \(\ell^1\), and all count maps contract this perturbation. Also replace the closed efficiency interval in the fit by a finite grid of mesh at most \(s/64\), including endpoints (one point for a singleton interval). For each legal \(p\),
\[
 \|T_\eta p-T_{\eta'}p\|_1\le 2\mu(p)|\eta-\eta'|\le2|\eta-\eta'|.
\]
This follows by coupling each survival indicator with the same uniform random variable. Grid approximation thus adds at most \(s/32\). These two approximations leave every true law within \(s/16\) of its modeled binned sign class. Since the modeled classes are actual subsets of the two legal classes before binning, their binned cross-separation is still at least \(15s/16\), not just a heuristic stability estimate.

Determine the closer modeled class in empirical \(\ell^1\) distance, minimizing over the grid and over a finite linear program in the latent probabilities at each grid point. If the empirical binned law is within \(s/8\) of the true binned law, the distance to the correct modeled class is at most \(3s/16\) while that to the wrong one is at least \(15s/16-3s/16=3s/4\). The program has enough slack for certified finite numerical tolerances. With \(d=K+2\) bins and \(n\) i.i.d. counts, the expected empirical \(\ell^1\) error is at most \(\sqrt{d/n}\), by Cauchy--Schwarz and the binomial variances. For \(n\ge1024d/s^2\), Markov bounds the failure probability by \(1/4\) uniformly over both composite promises. The trial bound is \(O(s^{-3})\), giving \(\log n_{\min}=O_{\varepsilon,\eta_0}(1/\kappa)\) on the margin, and finite trials for each strictly subcritical interval. The fit does not require any physical scan of the unknown efficiency.

\paragraph{Matching logarithmic lower bound on the margin.} The two promises may choose the same efficiency anywhere in the allowed interval. Use the diagonal pair in the calibrated lower bound: mix the common zero-parity \((\delta_0+\delta_1)/2\) with weight \(\kappa\) of even/odd conditioned \(\mathrm{Bin}(\lfloor1/\kappa\rfloor,1/2)\), respectively. The means are at most one and the count total variation at that efficiency is exactly \(\kappa\eta^{\lfloor1/\kappa\rfloor}\) by its alternating binomial generating function. The product total variation is at most \(n\) times this number, so a test of worst error at most \(1/4\) needs
\[
 \log n_{\min}\ge \lfloor1/\kappa\rfloor\log(1/\eta_1)+\log(1/(2\kappa)).
\]
This applies even if extra attenuation is permitted; it can only process the complete count law. Taken with the upper bound, this gives the claimed uniform logarithmic order. The lower bound here is not a matched statement about the approach to \(w_c(\kappa)\).

\section{Relation to prior work and scope}

Laiho et al.\ \cite[Eq.~(1), Fig.~2 and the loss-matrix discussion]{laiho}
demonstrate displaced-parity readings and single-point Wigner
negativity with a time-multiplexed detector. Banaszek
\cite[Section III.1, Eqs.~(18),(20)--(22)]{bana} gives the lossy
count kernel and growing inverse parity weights. Instability
of that inverse statistic does not bound arbitrary tests.
Polyanskiy, Suresh and Wu \cite[Section 3, Eqs.~(37)--(39)]{psw}
use the same tangential observation-disk geometry in lossy
population recovery; Moitra and Saks \cite{ms} give related
robust inverses and optimization. Their functional is not the
boundary parity \(P(-1)\) for actual counts at a mean cap.
Our claim is the normalized boundary estimate and its matched
use in this composite experiment, not a new thinning or
conformal-map technique.

Rossi, Olivares and Paris \cite{rossi} use multiple nominal
efficiencies for on/off reconstruction and study fluctuations
about them. This differs from a fixed but unknown absolute
scale and an equality of complete number-resolved laws.
Fiur\'a\v{s}ek \cite{fiu} studies bounds on parity from
tomographically incomplete multiplexed data, not the
present calibration overlap. At overlap the nuisance
efficiency may differ between the two explanations; the
result is not indistinguishability at one common known
efficiency. There is no claim for efficiency drift, movable
displacements, additional modes, loss-environment readout,
finite range or calibration by separate auxiliary signals.
All sample statements concern worst-case trial counts,
not optimal computational complexity, critical-window rates,
or implementation by the cited apparatus.

\section*{AI and data disclosures}
The author formulated the research questions and directed the research. The AI assistant carried out the research and drafted most of the manuscript under the author's direction. The author personally checked and understood some, but not all, parts of the work.

No external datasets were used or generated.

\end{document}